\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Recovering addition and ring actions}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Recovering Addition and Ring Actions from Coset Partitions},
  pdfkeywords={coset partitions, finite abelian groups, ring actions, reflexivity, covering radius}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\newcommand{\lead}[1]{\par\smallskip\noindent{\bfseries #1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\begin{document}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Lat}{\operatorname{Lat}}
\newcommand{\opRef}{\operatorname{Ref}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\soc}{\operatorname{soc}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\cP}{\mathcal P}
\newcommand{\cM}{\mathcal M}
\newcommand{\cT}{\mathcal T}
\newcommand{\cL}{\mathcal L}
\newcommand{\xb}{\mathbf x}
\newcommand{\yb}{\mathbf y}
\newcommand{\si}{^{\oplus s}}
\title{Recovering Addition and Ring Actions\\from Coset Partitions}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
An observation partitions a finite set according to equality of
answers. We ask which additive groups and ring actions can be
recovered when the points and the answers may be renamed. For a
finite abelian group $A$, we classify the abelian groups on which
all subgroup partitions of $A$ can be realized by a single
bijection. At most $\lfloor\log_2 |A|\rfloor$ specified
partitions suffice to test a given bijection. Cyclic groups of
order $2^a$ require $a-1$. For a finite ring, two coordinate
partitions, a diagonal and graphs of right multiplication by
generators determine the ring from two copies of its left regular
module. We give a polynomial-time algorithm that recognizes
explicit tables admitting such a realization and recovers both
operations without marked columns. For a general module we use
all submodule partitions on a known number of copies. The exact
uniqueness test combines reflexive closure with a separate test
for proper subrings.
For commutative image rings acting on modules of composition length
$d\ge4$, exactly $\lfloor d/2\rfloor$ copies suffice in the worst
case, even against arbitrary competing actions.
The bound is attained also in characteristic four.
\end{abstract}


\section{Introduction}

Consider three readings of an ordered pair,
\[
                              x,\qquad y,\qquad x+y.
\]
Take the entries first in the cyclic group $C_4$ and then in
$C_2\oplus C_2$, with $C_n=\Z/n\Z$. Each reading leaves four
possibilities. Any two determine the pair. Even the sizes of all
nonempty intersections of answer classes agree. Yet no simultaneous
renaming of the points and answers identifies the two triples.
For instance, changing $y$ by one in the cyclic table can require
a four-cycle of the $x$ labels to keep the sum unchanged. In the
other table the corresponding permutations have order at most
two. The same argument works with any choice of two readings as
coordinates.

\lead{Data and comparison}
A reading on a finite nonempty set $X$ is a function with its
actual image as answer set. Its partition is the equivalence
relation of having equal answers. Two readings have the same
partition exactly when one is obtained from the other by a
bijection of answers. A \emph{menu} is a set of these partitions.
A point bijection carries a menu \emph{into} another if it sends
each partition to a member of the target menu. It carries it
\emph{onto} the other if the transported menus are equal. Answer
symbols can be changed in each column separately. The point
bijection is common to all columns. The input is the table of
answers over all candidates, with no need to know any of the
original names.

On an abelian group $A$, the subgroup $H$ gives the partition
$\pi_H$ whose pairs satisfy $x-y\in H$. Such a partition represents
the quotient reading $A\to A/H$. We use two elementary operations on
relations repeatedly.
\[
         \pi_H\cap\pi_K=\pi_{H\cap K},\qquad
         \pi_H\circ\pi_K=\pi_{H+K}.
\]
The second identity follows by inserting an intermediate point.
A point bijection respects both operations. Translations preserve
each partition, so in a comparison of groups we can always arrange
that zero maps to zero. Then the image of the block $H$ determines
the target subgroup, but testing that block alone would miss what
happens to its other cosets.

\lead{Results}
We first ask how to recognize a common addition in tables with
bijective coordinate slices. Theorem~\ref{thm:latin} gives a test
using permutations read directly from the tables. Next we start
with every subgroup partition of an abelian group. In each primary
component the second largest cyclic factor determines how much
freedom remains on the largest one. Theorems~\ref{thm:short}
and~\ref{thm:host} classify both the admissible point maps and
the possible target groups. Corollary~\ref{cor:affine} separates
uniqueness of group type from preservation of the operation.

For rings, the decisive extra information comes from applying
the same scalars on several copies. Theorem~\ref{thm:ring}
recognizes and reconstructs rings from a sparse menu on two copies
of the left regular module.
For arbitrary modules we compare \emph{complete} menus of
submodule partitions. Theorems~\ref{thm:unmarked}
and~\ref{thm:unique} reduce unlabeled recovery to two tests in
an endomorphism ring. Theorem~\ref{thm:block} computes both tests
for a family with square-zero radical. Theorem~\ref{thm:sharp}
gives a sharp bound in terms of module length.

\lead{Relation to earlier work}
The single group table in the opening example is a classical
isotopy problem. See Bailey, Cameron, Praeger and Schneider
\cite[Theorem~2.5]{bailey} for the group-isomorphism conclusion.
Artamonov, Chakrabarti and Pal \cite[Theorem~2.4]{art} give a
permutation commutation test for a single Latin square to be
isotopic to an abelian group. We require compatible labels on
each shared input across several readings of different arities.
For groups, the normalized coset requirement
appears in Schmidt \cite[Theorem~1.2(b)]{aff}, who also gives
the $C_4$ to $C_2^2$ example for the one-way condition. His
affinities impose a two-way subgroup correspondence. Suter and
Zagier \cite{suter} study permutations preserving each subgroup
congruence individually. Our one-way problem can also be phrased
in their terms. A possible target group acts regularly by
translations pulled back to $A$, preserving each congruence.
Conversely the orbit map of any regular abelian group of such
permutations transports all the congruences to translation-invariant
equivalences, hence to coset partitions. We give explicit tests
and a classification of all possible targets. Abstract subgroup
lattice embeddings \cite{schmidt} need not come from a point map.

For a primary group whose two largest cyclic factors have equal
orders, the rigidity implication also follows from N\"obauer's
affine completeness result \cite{nobauer}. Pulling back target
addition gives a congruence-preserving binary operation. An affine
polynomial with zero as identity must be the original sum.
Similarly, Saks \cite[Theorem~3.1]{saks} proves affine completeness
of the free module of rank two. For the complete regular-module
menu this already implies ring rigidity. After centering, the
pulled-back target addition is the source addition and every
pulled-back scalar is a left multiplication. This embeds the
target ring in the source ring, and the orders agree. Our sparse
version identifies a sufficient subfamily and recovers the
operations without marked columns.

Diagonal interpolation and the low-rank description of reflexive
closure have a long history \cite{azoff,fnw89,fnw97}. We use that
theory to identify the largest compatible action. The remaining
issue is whether a proper subring can give precisely the same
data. Example~\ref{ex:small} exhibits this obstruction even when
the given action is already reflexive.

\begin{center}
\small
\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}p{.21\linewidth}p{.37\linewidth}p{.34\linewidth}@{}}
\toprule
Setting & Information supplied & Question answered\\
\midrule
Latin readings & Coordinate columns and tables with bijective slices
 & Can all columns use one addition?\\
Abelian groups & A source decomposition and a bijection to a given group
 & Does the map transport every subgroup partition?\\
Regular modules & An explicit table with no marked columns
 & Does a two-copy realization with a generating list exist?\\
General modules & The full family on a known number of copies
 & Can another scalar action give the same family?\\
\bottomrule
\end{tabular}
\end{center}

\Needspace{11\baselineskip}
\section{When several Latin readings admit one addition}\label{sec:latin}

Suppose the menu contains coordinate readings whose joint answer
identifies $X$ with $\prod_{i=1}^r A_i$, omitting singleton factors.
An additional reading $f:X\to Y$ is \emph{Latin} if it is bijective
in each coordinate on which it depends, whenever the other
coordinates are fixed. We require this of every additional reading.
Thus a nonconstant unary reading simply renames an axis.

Fix an active coordinate $i$ of $f$. Write $F_{i,u}:A_i\to Y$
for the slice with the other active coordinates fixed at $u$.
If the context changes from $u$ to $u'$ in at most one place, there
is a unique way to change $i$ so as to retain the answer. Collect
all such permutations on $A_i$,
\[
          T=F_{i,u'}^{-1} F_{i,u},
\]
in a set $\cT_i$ \emph{across the entire menu}. This set is
unchanged by renaming answers. We call $i$ isolated if it occurs in
no reading with at least two active coordinates.

\begin{theorem}[Simultaneous coordinatization]\label{thm:latin}
All the partitions are coset partitions for one abelian group
structure on $X$ if and only if, for each $i$, the members of
$\cT_i$ commute pairwise. On every nonisolated axis the group
$\langle\cT_i\rangle$ then acts regularly and determines addition
once an origin is chosen. After renaming its answers, each
multivariate reading is a sum of isomorphisms from its active axes.

The group on $X$ can be taken to be a product of vector spaces
over prime fields, with linear quotients on each primary component,
if and only if in addition
\[
 T^{\rad(|A_i|)}=1\quad(T\in\cT_i),\qquad
                    \rad(n)=\prod_{p\mid n}p .
\]
\end{theorem}
\begin{proof}
In an abelian realization, identify each coordinate answer set
with its quotient group. The joint coordinate map is a bijective
homomorphism, hence a product decomposition. Each reading is now
a homomorphism to its quotient and is bijective on every active
axis. Consequently each $T$ is a translation. Translations commute
and, in the vector space case, their orders divide the displayed
square-free integer.

Conversely, on a nonisolated axis fix one multivariate reading,
one other active axis $h$, and the initial context. Vary just the
new value on $h$. For any $a,a'\in A_i$ the Latin property on $h$
gives a unique new value for which $T(a)=a'$, including the
unchanged context for the identity. Thus $\langle\cT_i\rangle$
is transitive. If the permutations commute, any element fixing
one point fixes its orbit pointwise. This gives regularity.
Identify each point with the unique group element carrying a
chosen zero to that point. Composition gives addition and all
the permutations become translations. Give isolated axes arbitrary
abelian group structures of the prescribed sizes.

To see why the same additions work in every context, fix $f$.
By changing one coordinate at a time we obtain
\begin{equation}\label{eq:slice}
           F_{i,u}(a)=F_{i,0}(a+t_{i,u})
\end{equation}
for suitable $t_{i,u}$. Choose an active axis $k$ and rename the
answers by $F_{k,0}^{-1}$. Write $g$ for the result and $B_i$ for
its restriction to axis $i$ through zero. Then $B_k$ is the
identity, $g(0)=0$, and increments on $k$ pass unchanged to $g$
by \eqref{eq:slice}. On axes $i,k$ with $i\ne k$, we have
$g(a,d)=B_i(a)+d$. Compensating for a change from $0$ to $d$
on $k$ gives
\[
              B_i(a+\delta(d))=B_i(a)-d .
\]
Taking $a=0$ shows that $B_i(\delta(d))=-d$. As $B_i$ is
bijective, $\delta(d)$ runs through the whole axis. This proves
additivity of $B_i$. Now \eqref{eq:slice} makes the increment
on each axis independent of context. Adding one coordinate at a
time gives $g(x)=\sum_i B_i(x_i)$ over active indices. Constants
and unary readings give the trivial quotient and the coordinate
quotients.

Finally the power condition bounds the exponent of the abelian
group generated by $\cT_i$. Each primary component is therefore
elementary abelian. Choose the same property on isolated axes.
All homomorphisms split by primes and are linear there.
\end{proof}

\begin{corollary}\label{cor:two}
With the coordinate readings retained, failure of either
realization has a witness using at most two additional readings.
Both the test and the construction take polynomial time in the
explicit tables.
\end{corollary}
\begin{proof}
A failed power test uses one permutation, and failed commutation
uses two. All slices and permutations can be enumerated directly.
In the commuting case the single family obtained by varying $h$
already gives every translation, by regularity. Thus one can
tabulate addition without enumerating a large permutation group.
\end{proof}

\begin{example}[Two different failures of separate tests]\label{ex:latin}
On $\F_5^2$ take $x+y$ and $\sigma(x)+y$, where $\sigma=(0\ 1)$.
Either reading works with the coordinates. Together they give on
the first axis $t:x\mapsto x+1$ and $u=\sigma^{-1}t\sigma$.
Here $tu(0)=3$ and $ut(0)=0$, so both readings are needed.

On $(\F_2^2)^3$ consider instead a single reading, with subscripts
denoting components,
\[
               f(x,y,z)=x+y+z+(0,y_1z_1).
\]
It is Latin. Fixing $y$ or $z$ gives a translated sum with an
invertible linear change on one input. Fixing $x$ gives, up to
translation, addition modulo four in binary with the low bit
first. Thus each binary slice separately has an abelian model.
Yet the slices $z=0$ and $y=0$ force the usual vector translations
on all three axes. With the displayed origins, the restrictions
to each axis are identities. Theorem~\ref{thm:latin} would then
give $x+y+z$, contrary to the extra term.
\end{example}

\section{All subgroup partitions of a finite abelian group}\label{sec:abel}

Write $\cP(A)=\{\pi_H:H\le A\}$. A finite abelian group $B$ is a
\emph{host} for $A$ if a single bijection $\varphi:A\to B$ carries
$\cP(A)$ into $\cP(B)$. The target may have more partitions.
We first characterize the individual bijections that work, then
determine the possible targets.

\subsection{Testing a given bijection}
Write
\[
 A=\bigoplus_{p\mid |A|} A_p,\qquad
 A_p=L_1\oplus\cdots\oplus L_r,\qquad
 L_i=\langle e_i\rangle\simeq C_{p^{a_i}},\qquad
 a_1\ge\cdots\ge a_r\ge1 .
\]
The axes and exponents refer to one prime at a time. Write
$a=a_1$, $b=a_2$ if $r\ge2$ and $b=0$ otherwise. Put
$E=\bigoplus_{i>1} L_i$ and identify $L_1$ with $C_{p^a}$ by $e_1$.
The order of $L_2$, when present, controls how accurately increments
on $L_1$ must be preserved.

\begin{theorem}[Testing a bijection]\label{thm:short}
Given the displayed decomposition of $A$, one can select at most
$\lfloor\log_2|A|\rfloor$ members of $\cP(A)$ such that for
\emph{every} finite abelian $B$ and bijection $\varphi:A\to B$,
transporting those members into $\cP(B)$ suffices to transport
all of $\cP(A)$ into $\cP(B)$.

The maps that work, after translation to fix zero, are exactly
the products over primes of maps of the following form, in suitable
additive coordinates on $B_p$,
\[
 C_{p^a}\oplus E\longrightarrow T\oplus E,\qquad
 (x,e)\longmapsto(g(x),e).
\]
Here $T$ is abelian of order $p^a$, $g:C_{p^a}\to T$ is a bijection fixing zero,
$T_s=g(p^s C_{p^a})$ is a subgroup for $0\le s\le a$, and
\begin{equation}\label{eq:increment}
 g(x+p^s)-g(x)-g(p^s)\in T_{\min(a,s+b)}
         \qquad(0\le s<a,\ x\in C_{p^a}).
\end{equation}
\end{theorem}

\Needspace{13\baselineskip}
\begin{proof}
\lead{Selecting the partitions}
For each prime take the partitions of the subgroups listed
below, embedded in $A$ with all other primary components zero.
The universal relation may be discarded.
\begin{enumerate}[leftmargin=2em,label=(\roman*)]
\item If $r=1$, take $p^sL_1$ for $0\le s<a$.
\item If $p=2$ and $b=1$, take all $r$ axes and
$2^s L_1$ for $1\le s<a$.
\item In all other cases $r\ge2$. Use $V=L_2$ as a common
comparison axis. Set $Z=\bigoplus_{i=3}^r L_i$ and $U=L_1\oplus Z$.
Write points as $(x,z,y)$ in $L_1\oplus Z\oplus V$ and identify
$V$ with $C_{p^b}$ by $e_2$. Fix injections of groups
$\iota_i:L_i\hookrightarrow V$ for $i\ge3$. Take $U,V$ and
\begin{align*}
 G_i&=\{(x,z,y):y=\iota_i(z_i)\} &&(3\le i\le r),\\
 D_s&=\{(p^s d,z,d\bmod p^b):d\in\Z,\ z\in Z\}
                                             &&(0\le s\le a-b).
\end{align*}
\end{enumerate}
For $m=\sum_i a_i$ the first two lists have size at most $m$.
The third has size $a-b+r+1\le m+3-2b$. This is at most $m$
when $b\ge2$. Otherwise $p\ge3$ and $m\ge2$, so
$m+1\le m\log_2 p$. Summing the bounds $m\log_2 p$ over the
primes and using integrality gives the claim.

\lead{Recovering the axes}
Assume the selected partitions are transported and center $\varphi$.
For each tested subgroup $H$ the image subgroup is $\varphi(H)$,
by the block through zero. Preservation extends to sums and
intersections by the two identities in the introduction.
In case (iii) we recover the unlisted axes from
\[
 Z=U\cap D_{a-b},\quad
 L_1=U\cap\bigcap_{i\ge3}G_i,\quad
 L_i=Z\cap\bigcap_{\substack{j\ge3\\j\ne i}}G_j\quad(i\ge3).
\]
An empty intersection imposes no constraint. The first identity
uses $p^b\mid d$ when the $V$ coordinate vanishes. In all cases
the axes are now available. Their images form a direct sum of
the same respective orders and those at prime $p$ sum to $B_p$.
A coset of the sum of all axes except one fixes exactly the
remaining coordinate. Thus $\varphi$ is a product of axis
bijections. Write $T=\varphi(L_1)$ and use $g$ on $L_1$ and
$u_i$ on each $L_i$ for $i>1$.

\lead{Cases (i) and (ii)}
In (i) the given partitions immediately give the subgroups $T_s$
and \eqref{eq:increment} with $b=0$. In (ii) each shorter axis
has order two, hence its centered bijection is additive. For each
$s<a$ the increment by $2^s$ is in $2^s L_1$ and outside
$2^{s+1}L_1$. Thus the transported difference and $g(2^s)$
both represent the unique nonzero coset in $T_s/T_{s+1}$.
This proves \eqref{eq:increment} with $b=1$.

\lead{Case (iii), shorter axes}
The intersection $D_0\cap(L_1+V)$ is the graph of reduction
modulo $p^b$. Its image is a subgroup projecting bijectively
onto $T$, hence a homomorphism graph. The points $(1,y+1)$
and $(0,y)$ in these two axes differ by $(1,1)$. Their
transported difference lies on that graph with first coordinate
$g(1)$, giving $u_2(y+1)-u_2(y)=u_2(1)$. Thus $u_2$ is additive.
For $i\ge3$ the intersection $G_i\cap(L_i+V)$ is the graph of
$\iota_i$. Its image is the graph of an injective homomorphism
$h_i$ with $h_i u_i=u_2\iota_i$. Injectivity gives additivity
of $u_i$. Identify all these target axes with the source axes
by the resulting isomorphisms.

\lead{Case (iii), longest axis}
For $0\le s\le a-b$ we have
\[
      (D_s+V)\cap L_1=p^sL_1,\qquad D_s\cap L_1=p^{s+b}L_1.
\]
In particular $T_s$ and $T_{s+b}$ are subgroups. Both
$(g(x+p^s)-g(x),0,1)$ and $(g(p^s),0,1)$ belong to
$\varphi(D_s)$ by coset preservation. Subtracting gives
\eqref{eq:increment} in this range. At $s=a-b$ the error
subgroup is zero. Iteration at that step gives
$g(x+p^{a-b}d)-g(x)=d\,g(p^{a-b})$ for every integer $d$.
This also gives all the remaining subgroups $T_s$ and increments.

\lead{Every subgroup}
Conversely suppose the stated conditions hold. By addition of
successive increments, for every integer $d$,
\begin{equation}\label{eq:step}
 g(x+p^sd)-g(x)\equiv d\,g(p^s)\pmod {T_{s+q_s}},
 \qquad q_s=\min(b,a-s).
\end{equation}
In particular the differences on the left belong to $T_s$.
For fixed $x$ they exhaust $T_s$ by counting. Thus a difference
belongs to $p^s C_{p^a}$ exactly when its transported difference
belongs to $T_s$. Taking $x=0$ in \eqref{eq:step} also shows that
$T_s/T_{s+q_s}$ is cyclic of order $p^{q_s}$, generated by the
image of $g(p^s)$.

Let $H\le C_{p^a}\oplus E$ project onto $p^s C_{p^a}$. The case
$s=a$ is immediate. Otherwise put $L=H\cap E$. Modulo $L$, the
second coordinate is a well-defined homomorphism of the first,
so for some $v\in E/L$,
\[
 H=\{(p^s d,e): e+L=dv\},\qquad p^{q_s}v=0.
\]
Consequently there is a homomorphism $\theta:T_s\to E/L$
sending $g(p^s)$ to $v$ and vanishing on $T_{s+q_s}$. By
\eqref{eq:step} two source points differ by an element of $H$
exactly when their images differ by an element of the subgroup
\[
        \{(t,e):t\in T_s,\ e+L=\theta(t)\}.
\]
Finally every subgroup splits into its primary components, since
the primary projections are integer multiples of the identity.
This proves both assertions.
\end{proof}

\begin{proposition}\label{prop:needed}
For $A=C_{p^a}$ every list from $\cP(A)$ testing \emph{all bijections} in
Theorem~\ref{thm:short} must include the $a-1$ nontrivial proper
subgroup partitions, even with $B=A$.
\end{proposition}
\begin{proof}
If $p^s A$ is omitted, $1\le s<a$, interchange the two cosets
$p^{s+1}A$ and $p^{s-1}+p^{s+1}A$ by opposite translations,
fixing everything else. Coarser partitions than $\pi_{p^s A}$ are
preserved because both pieces lie in $p^{s-1}A$. Finer partitions
are preserved because each piece moves by translation. The image
of $p^s A$ meets two different cosets of $p^s A$, and no other
subgroup has that order.
\end{proof}
For $C_{2^a}$ the lower bound is just one below the universal
upper bound. In particular the coefficient of $\log_2|A|$ cannot
be decreased uniformly. The upper bound is attained for $C_2^2$
when all targets are allowed. Any one proper nontrivial partition
can be transported to the order-two partition on $C_4$, whereas
the three distinct partitions cannot all be sent there. The
cyclic lower bound does not apply to deciding only which
isomorphism types of hosts are possible.

\subsection{Which group and which addition?}
\begin{theorem}[Host classification]\label{thm:host}
A finite abelian group $B$ is a host for $A$ exactly when
$|B|=|A|$ and, for every $p\mid |A|$,
\[
\begin{array}{ll}
 b\ge2: & B_p\simeq A_p,\\[2pt]
 b\le1: & B_p\simeq T\oplus C_p^{\,r-1}
                \quad\text{for some abelian }T\text{ of order }p^a.
\end{array}
\]
In particular an elementary abelian host at every prime is
possible exactly when no primary component of $A$ contains
$C_{p^2}\oplus C_{p^2}$.
\end{theorem}
\begin{proof}
Use Theorem~\ref{thm:short}. If $b\ge2$, then for $0\le s\le a-2$
the quotient $T_s/T_{s+2}$ is cyclic of order $p^2$, as a quotient
of the cyclic group in \eqref{eq:step}. Hence
$pT_s+T_{s+2}=T_{s+1}$ by uniqueness of the subgroup of order $p$.
Starting with $pT_{a-1}=0=T_a$, backward induction gives
$pT_s=T_{s+1}$, since $T_{s+2}=pT_{s+1}\subseteq pT_s$.
Thus $T$ is cyclic. The converse in this case follows by isomorphism.

If $b\le1$, choose any chain $T=T_0>\cdots>T_a=0$ with each
index $p$. Choose representatives $t_s(d)$ for $d\in\F_p$
through an isomorphism $\F_p\to T_s/T_{s+1}$, with $t_s(0)=0$.
Set
\[
    g\left(\sum_{s=0}^{a-1}p^s d_s\right)
      =\sum_{s=0}^{a-1}t_s(d_s),\qquad 0\le d_s<p.
\]
The least digit where two inputs differ separates the outputs in
the corresponding successive quotient, so $g$ is a bijection with
the given flag. Adding $p^s$ leaves lower digits unchanged and
increases digit $s$ by one modulo $p$. This proves
\eqref{eq:increment}, including any carries to higher digits.
\end{proof}

For instance $C_4\oplus C_4$ admits a subgroup-lattice embedding
into $C_2^4$ by Schmidt's Theorem~A \cite{schmidt}, but the same
embedding problem for actual partitions has no solution. In
contrast, $C_8\oplus C_2$ admits such a realization on $C_2^4$.

Call a map \emph{affine} if it is a translation of an additive
isomorphism. Determining the group type does not generally force
the map to be affine.

\begin{corollary}[Rigidity of the operation]\label{cor:affine}
Every bijection from $A$ into a host that preserves all the
partitions is affine if and only if, at every prime, either
$a=b$ or $A_p$ is $C_2$ or $C_3$. If only hosts isomorphic to
$A$ are allowed, the additional permitted primary components are
$C_4\oplus C_2^t$ for $t\ge0$.
\end{corollary}
\begin{proof}
For $a=b$, \eqref{eq:increment} with $s=0$ makes $g$ additive.
When $a=1>b$, all permutations fixing zero on $C_p$ are allowed.
They are all additive exactly for $p=2,3$, by comparing $(p-1)!$
with $p-1$.

Suppose $a>b$ and $a\ge3$. Use $T=C_{p^a}$ and write $d_1(x)$
for the second base-$p$ digit, starting from the least significant.
The bijection
\[
               g(x)=x+p^{a-1}d_1(x)
\]
preserves the flag, since it shifts only the highest digit using
a lower one. The correction vanishes modulo $p^b$ for $s=0$.
For $s=1$ the second digit increases by one modulo $p$, and
for $s\ge2$ it is unchanged. This verifies \eqref{eq:increment}.
Yet $g(1)=1$ and $g(p)\ne p$. For example, on $C_8\oplus C_4$
the group type is forced, but this map sends $2$ to $6$ on
the first axis while fixing $1$.

Finally suppose $a=2>b$. A nonisomorphic elementary abelian host
is allowed. For an isomorphic host $T$ must be cyclic. For odd $p$,
the map $g(x)=x+p(x\bmod p)^2$ preserves the flag, satisfies
\eqref{eq:increment} and has $g(2)\ne2g(1)$. For $p=2$, any
zero-preserving flag bijection of $C_4$ fixes its element of order
two and permutes the generators, hence is additive. The primewise
statements combine by Theorem~\ref{thm:short}.
\end{proof}

\section{Recovering a finite ring from two copies}\label{sec:ring}

Throughout the rest of the paper all rings are finite, associative
and unital with $1\ne0$, all actions are on the left, and all ambient modules are finite
and nonzero. On a module $A$ we study the image ring
$R\le\End_{\Z}(A)$, with the same identity. The kernel of the original
scalar action is invisible to all submodule partitions. Write $A^s$ for $s$
copies with the same scalar acting on all coordinates.

\subsection{Recovering the coordinates up to a module automorphism}
The two coordinates and the difference form a classical system
of three equivalence relations. For maps preserving these fixed
relations compare Delhomm\'e et al.\ \cite[Theorem~3.2]{delhomme},
using inversion on the second input to pass between sum and
difference. Here their target submodules are unspecified, so
we must also recover the target summands.

\begin{lemma}[Alignment]\label{lem:align}
Let $A,B$ be modules over $R,S$ respectively and $s\ge2$.
A bijection $\varphi:A^s\to B^s$ carries the partitions defined by
\[
 K_i=\{\xb:x_i=0\}\quad(1\le i\le s),\qquad
 D_i=\{\xb:x_1=x_i\}\quad(2\le i\le s)
\]
to partitions by $S$-submodules if and only if, after a translation
and an $S$-module automorphism of the target, it equals
$u^{\oplus s}$ for a single additive isomorphism $u:A\to B$.
\end{lemma}
\begin{proof}
Translate to make $\varphi(0)=0$. The images of the axes
$\bigcap_{j\ne i}K_j$ are $S$-submodules $P_i$. Intersections
and sums of their defining relations are preserved, so
$B^s=\bigoplus_i P_i$. Each $\varphi(K_i)$ is the sum of the
other summands. Preserving its cosets means that coordinate $i$
in this decomposition depends only on $x_i$. Thus we have
bijections $u_i:A\to P_i$ fixing zero.

The intersection of $\varphi(D_i)$ with $P_1\oplus P_i$ is
complementary to both axes there. It is the graph of an
$S$-isomorphism $h_i:P_1\to P_i$, and $u_i=h_i u_1$. Identify
all $P_i$ with $P_1$ in this way. In the first two positions,
$(x+y,y)$ and $(x,0)$ lie in the same diagonal coset. Therefore
\[
                   u_1(x+y)-u_1(x)=u_1(y).
\]
Finally $P_1^s\simeq B^s$ as $S$-modules implies $P_1\simeq B$.
Indeed Krull--Schmidt uniqueness for finite-length modules
\cite[Theorem~4.17]{ks} gives equal multiplicities of each
indecomposable after multiplication by $s$, hence before it.
Choosing such an isomorphism in every aligned summand gives the
required automorphism and $u$. The reverse implication holds
because coordinate equalities give submodule partitions, and
the allowed target changes permute the full family of submodule
partitions.
\end{proof}

\subsection{Sparse recovery and recognition without marked columns}
On the left regular module $R$ put $\rho_a(x)=xa$. On
$R^2$ the graph $\Gamma_a=\{(x,xa):x\in R\}$ is a left submodule.
Its partition can be read as $y-xa$. We use unital generating sets. We call a list consisting of
the two coordinate partitions, $\pi_{\Gamma_1}$ and
$\pi_{\Gamma_a}$ for the elements $a$ of some generating set
a \emph{generating list}. Repeated columns are immaterial.

\begin{theorem}[Recovery from two copies of the regular module]\label{thm:ring}
Let $R$ be a finite ring.
\begin{enumerate}[leftmargin=2em,label=(\roman*)]
\item If a bijection to $S^2$ carries a generating list on $R^2$
into the family of left $S$-submodule partitions, then $R\simeq S$.
The same bijection takes the two complete families onto one another.
Conversely a ring isomorphism induces such a bijection.
\item There is a generating list of size at most
\[
                3+\left\lfloor\log_2\frac{|R|}{\operatorname{char}R}
                       \right\rfloor .
\]
\item Given any finite explicit table, one can decide in polynomial
time whether it can be labeled as left submodule partitions on
two copies of some finite ring so that its columns include a
generating list. On success one recovers the ring tables up to
isomorphism and a labeling of the rows. No axes, generators
or origin need be marked.
\end{enumerate}
\end{theorem}

\begin{proof}
\lead{Rigidity}
Let $G$ be the generators in the list. Apply Lemma~\ref{lem:align}
with $s=2$. After alignment, the image of $\Gamma_a$ for $a\in G$
is the graph of $u\rho_a u^{-1}$, so this map is $S$-linear. Since
\[
      \rho_a+\rho_b=\rho_{a+b},\qquad \rho_b\circ\rho_a=\rho_{ab},
\]
these maps generate a unital copy of $R^{\op}$ inside
$\End_S({}_S S)=S^{\op}$. The last identification uses
$f(x)=xf(1)$. Equality of candidate counts gives $|R|=|S|$.
Thus for a ring isomorphism $\sigma:R\to S$ we have
\[
              u(xa)=u(x)\sigma(a),\qquad u(a)=u(1)\sigma(a)
              \quad(x,a\in R).
\]
As $u$ is onto, $u(1)$ has a right inverse and hence is a unit
by finiteness. Therefore $u(rx)=\tau(r)u(x)$ for
$\tau(r)=u(1)\sigma(r)u(1)^{-1}$. Thus the aligned bijection carries the full
submodule families onto each other. Undoing the target changes
preserves this conclusion for the coset partitions. Applying an isomorphism
coordinatewise proves the converse. Starting with the prime
subring of order $\operatorname{char}R$, each adjunction of an
element outside the current subring at least doubles its additive
order. This gives (ii).

\lead{Step 1. Candidate coordinates}
For (iii) reject unless the number of rows is $n^2$ with $n\ge2$.
Call two partitions complementary if each class of either meets
each class of the other in exactly one row. Try every ordered
triple of pairwise complementary columns with $n$ actual answers
each. The first two give coordinates and a chosen row gives the
origin. The origin class of the third is a bijection between
the coordinate sets. Use it to give both coordinates the same
labels in a set $P$ with chosen zero. Denote the third reading
by $d$. Define addition by the unique solution
\begin{equation}\label{eq:add}
                 z=x+y \quad\Longleftrightarrow\quad
                        d(z,y)=d(x,0).
\end{equation}
Uniqueness follows from complementarity with the second coordinate.
Discard the triple unless this defines an abelian group with
the chosen zero.

\lead{Step 2. Candidate multiplication}
For every column complementary to the first coordinate, use
its origin class to read a graph $y=f(x)$. Discard the triple
if any such $f$ fails additivity. Close the maps and the identity
under pointwise addition and composition. Discard the triple if more than
$n$ maps occur at any stage, or if closure stops below $n$.
At size $n$, once closed, the resulting set $F$ is a ring with
pointwise addition and the product
\[
                          f*g=g\circ f.
\]
Additive inverses exist by finiteness. This order of composition matches
right multiplication on a left module.

\lead{Step 3. Realization and verification}
Try every $e\in P$ for which evaluation
$\epsilon_e:F\to P$, $f\mapsto f(e)$, is bijective. This gives
an additive identification. Label both axes by $F$ via
$\epsilon_e^{-1}$. For every column check that the class $H$
through zero is an additive subgroup of $F^2$ closed under all
left scalars, and that the partition is exactly $\pi_H$.
Accept the first successful labeling. Reject if all trials fail.

\lead{Soundness}
For $f,h\in F$ we have
\[
          f\bigl(\epsilon_e(h)\bigr)=f(h(e))
                                    =\epsilon_e(h*f).
\]
Thus each extracted graph becomes a graph of right multiplication.
The full partition check gives all of its cosets, including those
away from zero. The third column gives the identity graph, and
the extracted maps generate $F$. The first two are the coordinate
readings. Consequently acceptance certifies a generating list.
Any two successful realizations give isomorphic rings by (i).

\lead{Completeness and complexity}
In a valid realization take its coordinate readings and the
diagonal, translating the chosen row to zero. The third reading
now compares differences, so \eqref{eq:add} recovers addition.
Every graph extracted is a left-module endomorphism, hence a
right multiplication. The generators ensure that the closure
contains all $n$ such maps. The label corresponding to $1$
makes evaluation bijective and all columns pass the last check.
For $m$ columns there are at most $m^3$ triples. Before rejection
each closure needs at most $n+1$ distinct maps on $n$ points.
Each strict enlargement adds at least one map, and each trial
uses at most $n$ evaluations of the entire set of maps. All group,
submodule and coset checks use tables of size polynomial in
the explicit input length.
\end{proof}

\begin{example}[Why the size test alone can fail]\label{ex:separate}
On $P=\F_2^3$ take the partitions of $x,y,y-x$ and
$y-E_{12}x,y-E_{13}x$ on $P^2$, where $E_{ij}$ are matrix units.
The displayed triple gives $F=\langle I,E_{12},E_{13}\rangle_{\F_2}$
of order $8=|P|$. Yet for each $e$ the values $f(e)$ lie in
the span of $e$ and the first basis vector. No evaluation is
bijective. In fact no realization on two copies of a ring of
order eight is possible, even using another triple. Applying
Lemma~\ref{lem:align} to the displayed coordinate and diagonal
partitions would conjugate $F$ into the right multiplications of
that ring. Equality of orders would give all right multiplications,
for which evaluation at $1$ is bijective. This is a contradiction.
\end{example}

\begin{example}[One copy can lose the characteristic]
The ideals of $\Z/4\Z$ and $\F_2[\epsilon]/(\epsilon^2)$ form
chains with orders $1,2,4$. A bijection matching the two blocks
of size two matches every partition on one copy. On two copies
the three basic columns distinguish the additive groups by
Lemma~\ref{lem:align}. For the dual numbers, adjoining the graph
of $f:x\mapsto x\epsilon$ yields the four maps $0,1,f,1+f$,
with $1$ denoting the identity. Evaluation at the ring unit
realizes all four values.
\end{example}

\section{Which ring acts on a general module?}\label{sec:action}

For a fixed finite abelian group $A$ put $E=\End_{\Z}(A)$.
Let $R\le E$ be a unital subring. At level $s\ge1$ the complete
family is
\[
 \Lat_s(R)=\{H\le A^s:H\text{ is an }R\text{-submodule}\},\qquad
 \mathcal O_s(R,A)=\{\pi_H:H\in\Lat_s(R)\}.
\]
With fixed coordinates, equality of families is equality of these
lattices as sets of subgroups, by taking blocks through zero. With
unlabeled candidates we allow a bijection of the powers and require
equality of the transported families. In both comparisons the
level $s$ is given.

\subsection{The largest compatible action}
The following closure is the diagonal reflexive closure from
bimodule theory, with right scalars $\Z$
\cite[Lemma~1.4 and Proposition~1.5]{fnw89}. Define
\[
 \opRef_s(R)=\{T\in E:T\si H\subseteq H
                              \text{ for every }H\in\Lat_s(R)\}.
\]
Here $T\si$ acts on all coordinates by $T$. For $\xb\in A^s$ write
$R\xb=\{r\si\xb:r\in R\}$. We recall the basic facts to specify
the quantifiers that matter for recovery.

\begin{lemma}\label{lem:ref}
The closure is the largest unital subring of $E$ with the same
level-$s$ family as $R$, and
\begin{equation}\label{eq:orbit}
       T\in\opRef_s(R)\quad\Longleftrightarrow\quad
       T\si\xb\in R\xb\quad\text{for every }\xb\in A^s .
\end{equation}
It equals $R$ as soon as $s$ reaches the minimum number of
additive generators of $A$.
\end{lemma}
\begin{proof}
Apply invariance to the cyclic submodule $R\xb$ for necessity.
For sufficiency every submodule containing $\xb$ contains
$R\xb$. The stabilizers in the definition are unital subrings.
Their intersection contains $R$, preserves its entire lattice
and contains any other action with that lattice. Finally, on a
tuple of additive generators, padded with zeros if needed, one
element of $R$ must agree with $T$ simultaneously. This determines
$T$ on $A$.
\end{proof}

In particular, equality of lattices is equivalent to equality of
closures. It is also equivalent to equality of all the sets
$R\xb$, since each is the least submodule containing $\xb$.

\begin{theorem}[Unlabeled comparison]\label{thm:unmarked}
For $s\ge2$ a bijection $A^s\to B^s$ carrying
$\mathcal O_s(R,A)$ into $\mathcal O_s(S,B)$ exists if and only
if some additive isomorphism $u:A\to B$ satisfies
\[
                         u^{-1}Su\subseteq\opRef_s(R).
\]
A bijection carrying the family \emph{onto} the target family
exists if and only if for some such $u$,
\[
                     u^{-1}\opRef_s(S)u=\opRef_s(R).
\]
\end{theorem}
\begin{proof}
The source family includes the coordinate and diagonal partitions
of Lemma~\ref{lem:align}. The permissible target changes preserve
the entire target family. After alignment the condition is
precisely that every $R$-submodule of $A^s$ be invariant under
$u^{-1}Su$. Equality is characterized by Lemma~\ref{lem:ref},
since the closure commutes with additive conjugation. Conversely
use $u\si$ in each case.
\end{proof}

\subsection{A second test for smaller actions}
Even a ring equal to its closure may have a smaller competitor.
To decide uniqueness we need to separate $R$ both from outside
operators and from proper subrings.

For any finite abelian group $D$ let $\widehat D=\Hom(D,\Q/\Z)$.
Use $\perp$ for annihilators in the pairing between a group and
its character group. We use elementary finite duality. Characters
separate points by cyclic decomposition, and characters of a
subgroup extend by adjoining one generator at a time. Indeed, if
$mx$ is the first positive multiple in the subgroup, choose a
value at $x$ whose $m$-fold multiple is the prescribed value at
$mx$. This proves extension and the double-annihilator identity.

The following character formulation is motivated by low-rank
annihilator tests for operator spaces \cite{azoff,kraus}.
For $\eta\in\widehat E$ let $w(\eta)$ be the least $k\ge0$ for which
\[
       \eta(T)=\sum_{i=1}^k\chi_i(Tx_i),\qquad x_i\in A,\quad
                    \chi_i\in\widehat A .
\]
Evaluation on an additive generating tuple embeds $E$ into a
power of $A$. Extension of characters shows that this length is
finite. Over $A=\F_p^n$, identifying characters by the entrywise
matrix pairing divided by $p$ modulo one, $w$ is matrix rank.
Indeed each evaluation contributes a rank-at-most-one matrix,
and a rank factorization gives the converse.

\Needspace{11\baselineskip}
\begin{lemma}[Separation by a tuple]\label{lem:dual}
For $s\ge1$,
\[
       \opRef_s(R)=
       \big\langle\eta\in R^\perp:w(\eta)\le s\big\rangle^\perp .
\]
\end{lemma}
\begin{proof}
A character of length at most $s$ factors through
$T\mapsto T\si\xb$ for some $\xb\in A^s$. It vanishes on $R$
precisely when the corresponding character of $A^s$ kills
$R\xb$. Thus every $T$ in the closure passes all these tests.
If $T\si\xb\notin R\xb$, a character of $A^s/R\xb$ detects that
coset. Pull it back along evaluation to obtain a failed test.
\end{proof}

Let $\cM(R)$ denote the maximal proper subrings of $R$ containing
the same identity. Define
\begin{align*}
 \alpha(R)&=\min\{k\ge0:\langle\eta\in R^\perp:w(\eta)\le k\rangle
                                    =R^\perp\},\\
 \beta(R)&=\max_{M\in\cM(R)}
                 \ \min_{\eta\in M^\perp\setminus R^\perp} w(\eta),
                       \qquad\max\varnothing=0 .
\end{align*}
Each inner minimum exists by strict inclusion and duality.
The two quantities answer different questions. The first measures
how many simultaneous inputs suffice to rule out every extra map.
The second measures how many suffice to detect the loss of maps
when the acting ring is reduced. Neither quantity depends on a
choice of coordinates on $A$.

\begin{theorem}[Exact uniqueness threshold]\label{thm:unique}
In fixed coordinates $R$ is the unique unital action with its
level-$s$ family if and only if
\[
                       s\ge\max\{\alpha(R),\beta(R)\}.
\]
At $s\ge2$ this is also necessary and sufficient for the unlabeled
family to determine the action up to additive conjugacy, and even
for it to determine just the abstract image ring up to isomorphism.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:dual}, $s\ge\alpha(R)$ exactly when
$\opRef_s(R)=R$. If this fails, the closure is a strictly larger
competitor. If it holds, any competitor is contained in $R$.

For $M<R$, the two families differ exactly when some tuple
satisfies $M\xb\subsetneq R\xb$. Separating these subgroups by a
character and pulling back along evaluation is equivalent to
finding $\eta\in M^\perp\setminus R^\perp$ of length at most $s$.
Conversely such an $\eta$ gives a separating tuple by its
expression as a sum of evaluations. Thus $s\ge\beta(R)$ exactly
when all maximal proper unital subrings are separated. Every
proper unital subring is contained in one of these, so the same
separating tuple works for it. If this test fails, a maximal
proper subring itself is a competitor.

For $s\ge2$, Theorem~\ref{thm:unmarked} brings every unlabeled
competitor into fixed coordinates. Failure of either test already
gives a competitor there of different order, proving the last
assertion.
\end{proof}

\section{Square-zero actions and a sharp bound for commutative rings}
\label{sec:block}

\subsection{All competitors in a block example}
Take $U=\F_q^a$, $Y=\F_q^b$ with $a,b>0$, $V=U\oplus Y$,
and $L=\operatorname{Mat}_{a\times b}(\F_q)$. In this subsection
$\perp$ denotes orthogonality for the entrywise pairing over $\F_q$.
For an $\F_q$-subspace $W\le L$ let
\[
 R_W=\left\{\begin{pmatrix}\lambda I_a&B\\0&\lambda I_b\end{pmatrix}:
                 \lambda\in\F_q,\ B\in W^\perp\right\}.
\]
The strictly upper blocks multiply to zero. Thus $R_W$ is a
commutative local ring of order $q^{1+ab-\dim W}$ with residue
field $\F_q$. Define
\[
 W_s=\operatorname{span}_{\F_q}\{C\in W:\rk C\le s\},\quad
 g(W)=\min\{s\ge0:W_s=W\},\quad
 \rho(W)=\max_{C\in L}\min_{D\in W}\rk(C-D).
\]
The last parameter is the rank-metric covering radius
\cite{byrne}. The first two measure which linear equations can
be tested on $s$ inputs.

\Needspace{15\baselineskip}
\begin{theorem}[Classification of competing actions]\label{thm:block}
Fix the displayed coordinates on $V$ for comparisons of
subrings, and allow arbitrary point bijections for unlabeled
comparisons.
\begin{enumerate}[leftmargin=2em,label=(\roman*)]
\item For $s\ge1$, $R_W$ and $R_Z$ give the same complete
level-$s$ family exactly when $W_s=Z_s$.
\item For $s\ge2$, $\opRef_s(R_W)=R_{W_s}$. Every unital subring
of $\End_{\Z}(V)$ giving the same family is $R_Z$ for some
$\F_q$-subspace $Z$ with $Z_s=W_s$.
\item The tests of Theorem~\ref{thm:unique} have the separate forms
\begin{align*}
 s\ge\alpha(R_W)&\quad\Longleftrightarrow\quad W_s=W
                                      &&(s\ge2),\\
 s\ge\beta(R_W)&\quad\Longleftrightarrow\quad \rho(W)\le s
                                      &&(s\ge1).
\end{align*}
Thus the least $s\ge2$ at which the complete unlabeled family
determines $R_W$ up to additive conjugacy is
$\max\{2,g(W),\rho(W)\}$.
\end{enumerate}
\end{theorem}
\begin{proof}
\lead{The equations visible on a tuple}
For a tuple of inputs $(x_i,y_i)$ the possible outputs are
$(\lambda x_i+B y_i,\lambda y_i)$ with a common $\lambda$ and
a common $B\in W^\perp$. For pure $Y$ inputs the first components
recover exactly the subspace
\[
             J_W(\yb)=\{(By_i)_{i=1}^s:B\in W^\perp\}\le U^s .
\]
These subspaces also determine all mixed outputs. The annihilator
of $J_W(\yb)$ consists of the tuples $(u_i)$ satisfying
\begin{equation}\label{eq:low}
                      \sum_{i=1}^s u_i y_i^{\mathsf T}\in W.
\end{equation}
Indeed the pairing with $B$ is $\sum_i u_i^{\mathsf T}By_i$.
The sums in \eqref{eq:low} run through all matrices of rank at
most $s$ as the tuples vary. Thus equality of the cyclic images
is equivalent to agreement on membership at rank at most $s$,
equivalently $W_s=Z_s$. This proves (i).

\lead{Why arbitrary additive competitors have the same form}
If $T\in\opRef_s(R_W)$ and $s\ge2$, it commutes with every scalar
$c\in\F_q$ by using the pair $(v,cv)$ in \eqref{eq:orbit},
padded by zeros. Hence $T$ is $\F_q$-linear.

Fix $0\ne x_0\in U$.
On $(x_0,0)$ the output determines a scalar $\lambda$. Pairing
that input with each $(x,0)$ and each $(0,y)$ forces
\[
                   T(x,y)=(\lambda x+By,\lambda y)
\]
for one linear map $B$. By \eqref{eq:low}, requiring
$(By_i)_i\in J_W(\yb)$ for every $\yb$ is precisely
$B\in W_s^\perp$. This condition also suffices on mixed inputs.

Any competing ring $S$ is contained in this closure. Its image
of $(x_0,0)$ must be the entire $\F_q$-line through that point
by equality of the cyclic images, using zero padding. Thus every
$\lambda$ occurs in some $\lambda I+N\in S$, where $N^2=0$.
Taking the $q$th power yields $\lambda I\in S$. Subtracting the
scalars now leaves an $\F_q$-subspace of upper blocks, necessarily
$Z^\perp$ for some $Z$. Part (i) finishes (ii).

\lead{Two ways to lose uniqueness}
By (ii) the closure equals $R_W$ exactly when $W_s=W$ for
$s\ge2$. This gives the test for $\alpha$. For $\beta$ we only
consider proper subrings of $R_W$. Even at $s=1$, a subring
with the same family must contain all field scalars by the
power argument above, since it already has the required block
form. It must therefore equal $R_Z$ for some $Z\supsetneq W$,
regardless of whether $W_s=W$.

If $\rho(W)>s$, choose $C$ such that every
member of $C+W$ has rank greater than $s$. Then
$Z=W+\F_q C$ has no new matrix of rank at most $s$, since a
nonzero coefficient can be scaled to one. Conversely if
$\rho(W)\le s$, every strict enlargement contains a nonzero
coset modulo $W$ with a representative of rank at most $s$.
Hence no proper subring has the same family exactly when
$\rho(W)\le s$. This is the test for $\beta$. Combining the two
conditions with Theorem~\ref{thm:unique} proves (iii).
\end{proof}

\begin{example}[A closed action with a smaller competitor]\label{ex:small}
Let $a=b=m\ge3$, $W=\langle E_{12}\rangle$ for a matrix unit,
and $Z=W+\langle I_m\rangle$. Every matrix $I_m+cE_{12}$ is
invertible, so $\rho(W)=m$ and $Z_s=W_s=W$ for $1\le s<m$.
At every $2\le s<m$ the ring $R_W$ is equal to its closure,
but $R_Z$ is a proper subring with exactly the same partitions.
For $m=3$ and $q=2$ the orders are $512$ and $256$. A basis
of $Y$ as a triple of inputs distinguishes the rings.
\end{example}

The two rank conditions also have an operator-space interpretation.
Let $D=W^\perp$. Call a linear subspace of maps $s$-reflexive
if joint interpolation on $s$ inputs forces a linear map to
belong to that subspace. By \eqref{eq:low}, $W_s=W$ is
$s$-reflexivity of $D$. Every subspace of $D$ is $s$-reflexive
exactly when every space containing $W$ is spanned by its
rank-at-most-$s$ matrices. This is equivalent to $W_s=W$ and
$\rho(W)\le s$, by the same coset argument applied to each
one-dimensional extension. Compare hereditary reflexivity in
\cite[Proposition~2.5]{choi} and the rank-one duality and affine
cosets in \cite[Proposition~7.4 and the following discussion]{pazzis}.
Part (ii) explains why this linear test suffices even when the
competing scalar action is unknown.

\subsection{A worst-case threshold in terms of composition length}
The number of copies can be bounded without knowing a ground
field. Write $d_R(A)$ for the composition length, equivalently
the number of strict inclusions in a longest chain of submodules.
Azoff \cite[Theorem~4.1 and Example~4.2]{azoff} proved the
half-dimension bound for complex matrices. Fuller, Nicholson
and Watters \cite[Theorem~6]{fnw97} proved the half-length
bound for finite-dimensional commutative algebras over any
field. They also noted that the sharpness examples work over
arbitrary fields. We adapt their proof to finite commutative
rings. Additive characters replace the linear dual, so the proof
also applies when no field of scalars exists, for example in
characteristic $p^2$. We then use the bound twice to prove
uniqueness of the action.

\Needspace{7\baselineskip}
\begin{lemma}\label{lem:length}
If $R$ is commutative and $s\ge\max\{2,\lfloor d_R(A)/2\rfloor\}$,
then $\opRef_s(R)=R$.
\end{lemma}
\begin{proof}
Take $T\in\opRef_s(R)$. On the pair $(x,rx)$, interpolation and
commutativity give $T(rx)=rT(x)$. Split the finite commutative
ring into its local factors and $A$ by the corresponding
idempotents. Indeed the Jacobson radical is nilpotent, so the
Chinese remainder theorem applies to sufficiently high powers
of the distinct maximal ideals. The summands are $T$-stable and
interpolation restricts to each. It suffices to find one scalar
on each summand, since these combine into one element of $R$.

Work over a local factor, still denoted $R$, with maximal ideal
$J$ and residue field $k$. Write the summand as $N\oplus D$,
splitting off simple summands into $D$ until none remain in $N$.
Both parts are $T$-stable by one-input interpolation. Then
\[
                 \soc N=\{x\in N:Jx=0\}\subseteq JN .
\]
Otherwise a simple line outside $JN$ maps injectively into
$N/JN$. A $k$-linear retraction onto its image, composed with
the quotient and the inverse on that line, would split it off.
If $N\ne0$, it follows that
\[
         \dim_k N/JN+\dim_k\soc N\le d_R(N)\le 2s+1.
\]
Here and below lengths of the summands are bounded by the original
length. At least one dimension is at most $s$.

If the top $N/JN$ has dimension at most $s$, lift a basis. The
lifts generate $N$ by nilpotence of $J$. On this tuple $T$
agrees with one scalar $r$, and $R$-linearity extends the
agreement to $N$. If the socle has dimension at most $s$, use
the character module $\widehat N$ with
$(r\chi)(x)=\chi(rx)$. The annihilator of $J\widehat N$ in $N$
is $\soc N$. Duality gives
$|\widehat N/J\widehat N|=|\soc N|$, so the dual top has
dimension at most $s$. The dual map $T^*\chi=\chi\circ T$
also has the interpolation property. Indeed the annihilator of
any submodule of $(\widehat N)^s$ is a submodule of $N^s$
preserved by $T\si$. Taking annihilators back gives invariance
under $(T^*)\si$. Applying the preceding generator argument to
$T^*$ and using separation by characters gives $T=r$ on $N$.

If $N\ne0$, choose a nonzero socle vector, which exists by nilpotence.
Pair it with each vector of $D$. The interpolating scalar must
agree with $r$ modulo $J$ on the first vector and therefore acts
as $r$ on the second. If $N=0$, the same pair argument starting
with any nonzero vector of $D$ gives a single residue scalar on
all of $D$. This finishes the local argument.
\end{proof}

\Needspace{17\baselineskip}
\begin{theorem}[Sharp commutative bound]\label{thm:sharp}
For $d\ge4$, the least level that suffices for every commutative
image ring with $d_R(A)=d$ is $\lfloor d/2\rfloor$. The complete
unlabeled family at that level determines the action up to
additive conjugacy among all finite unital image rings. No
commutativity or length assumption on the competitor is needed.
\end{theorem}
\begin{proof}
Suppose $s\ge\lfloor d/2\rfloor$. Align any competitor $S$ by
Theorem~\ref{thm:unmarked}. By Lemma~\ref{lem:length} we obtain
$S\subseteq R$. Hence $S$ is commutative. The level-one
submodules agree, since $H\le A$ is invariant exactly when
$H\times0^{s-1}$ is invariant. Consequently $d_S(A)=d_R(A)$.
Applying Lemma~\ref{lem:length} again gives
$S=\opRef_s(S)=\opRef_s(R)=R$.

For the lower bound take $a=\lfloor d/2\rfloor$, $b=d-a$, and
an $a\times b$ matrix $C$ of rank $a$. In Theorem~\ref{thm:block}
use $W=0$ and $Z=\langle C\rangle$. The two rings have distinct
orders and identical level-$s$ families for every $1\le s<a$.
Both modules have length $d$ because the rings contain the field
scalars and all simple factors are copies of the residue field.
For even $d$ and $C=I_a$ this is Azoff's trace-zero construction
\cite[Example~4.2]{azoff}, here paired with the full upper-block
space to compare two actions of different orders.
\end{proof}

The same worst-case level holds for commutative $\F_q$-subalgebras
acting on a space of dimension $d\ge4$ and containing the
scalars. In that case the module length is at most $d$, and the
lower examples already have dimension $d$.

\Needspace{16\baselineskip}
\begin{example}[Sharpness in characteristic four]\label{ex:four}
The same bound is attained even if both rings have characteristic
four. This tests the part of the length argument that requires
duality beyond vector spaces.

Write $d=2m+\delta$ with $m\ge2$ and $\delta\in\{0,1\}$.
Let $A=(\Z/4\Z)^m\oplus\F_2^\delta$, and choose the permutation
matrix $C$ of an $m$-cycle over $\F_2$. In particular $C$ is
invertible and $\langle C,I\rangle=0$ in the entrywise pairing.
For $B\in M_m(\F_2)$ put $N_B(x,z)=(2B\bar x,0)$ and define
\[
       R=\{aI+N_B:a\in\Z/4\Z,\ B\in M_m(\F_2)\},\qquad
       S=\{aI+N_B\in R:\langle C,B\rangle=0\}.
\]
Here $\bar x$ is reduction modulo two, and doubling embeds each
binary output coordinate into $\Z/4\Z$. Since $2I=N_I$, changing
$a$ by two and $B$ by $I$ leaves the operator unchanged. These
are the only duplicate descriptions, so the condition on $B$
is well defined. All products $N_BN_D$ vanish. Both rings are
commutative, with orders $2^{m^2+1}$ and $2^{m^2}$ respectively.
Reduction to the parity
of $a$ has square-zero kernel in each. Their residue field is
$\F_2$, so both lengths equal $\log_2|A|=d$.

On $s<m$ inputs, choose a nonzero column $v$ with
$v^{\mathsf T}\bar x_i=0$ for all $i$. Since $Cv\ne0$ there is a
column $u$ with $u^{\mathsf T}Cv=1$. Then $D=uv^{\mathsf T}$
satisfies $D\bar x_i=0$ for all $i$ and $\langle C,D\rangle=1$.
Replacing $B$ by $B+\langle C,B\rangle D$ reproduces the same
outputs by an element of $S$. Thus the complete families agree.
At $s=m$ the standard basis of the first summand distinguishes
all the operators, since the parity of $a$ is also determined
there. Hence $S$ and $R$ have different cyclic images at that level.
By Theorem~\ref{thm:sharp}, their distinct orders also rule out
an unlabeled equivalence at level $m$.
\end{example}

\lead{What the conclusions require}
The three recovery results use different amounts of information.
Theorem~\ref{thm:short} tests a specified point map and allows
extra target partitions. Theorem~\ref{thm:ring} searches for
coordinates and a ring as well. Rejection rules out realizations
containing a generating list. A table with fewer columns may
still be a table of submodule partitions. For a general action,
Theorem~\ref{thm:unique} compares complete families at the same
known level. Its uniqueness criterion does not require the target
ring to have a given order and makes no efficiency assertion
about enumerating maximal subrings.

\clearpage
\section{Finite checks}\label{sec:checks}

The source includes a stand-alone Python program after the
document. The checks compare alternative descriptions on small
inputs. None of the proofs uses the computations.

\begin{itemize}[leftmargin=1.4em,itemsep=3pt]
\item \textbf{Latin readings.} Normalizing a square by its first
row and column gives a loop. We compared commutation with
associativity and commutativity of this loop on all $2$, $12$
and $576$ labeled Latin squares of orders two, three and four.
At order four, $144$ also passed the elementary abelian test.
We checked both examples in Section~\ref{sec:latin}. When only
the two coordinates and the square are given at order four,
exactly $432$ triples passed the ring recognition test. Indeed,
with no additional generator the ring must be generated by its
identity, giving $\Z/4\Z$ in this case.
\item \textbf{Groups.} For each order $2,3,4,5,7,8,9$, we took
one representative of every abelian group type and every ordered
pair of types of that order. Of $207\,411$ zero-preserving
bijections, $2\,305$ passed. The short list agreed on every map
with the direct condition
$\varphi(x)-\varphi(y)\in\varphi(\langle x-y\rangle)$ for all
$x,y$. Indeed this condition makes every $\varphi(H)$ closed under
differences and sends each coset into, hence onto, a coset.
An additional $302\,436$ tests with a fixed companion coordinate
agreed with both the short list and the combination of
\eqref{eq:increment} and the subgroup condition. We also tested
$8\,031$ maps on seven groups with orders between $12$ and $81$,
including all single transpositions fixing zero on each group.
\item \textbf{Rings.} We permuted rows, columns and answer labels
four times each for $\Z/4\Z$, the dual numbers over $\F_2$,
$\F_4$, $M_2(\F_2)$ and the ring $P$ below. Across all trials
each of the $224$ ordered triples accepted by the algorithm yielded an
isomorphic ring. The program checks the operations by extending
trial images of generators. We tested the order of
multiplication using the following $32$-element ring over $\F_2$,
\[
             P=\left\{\begin{pmatrix}
                         a&u&v\\0&b&0\\0&0&c
                      \end{pmatrix}:a,b,c,u,v\in\F_2\right\}.
\]
Its radical $J$ consists of the strictly upper triangular members,
since it is square-zero and $P/J\simeq\F_2^3$. The conditions
$xJ=0$ and $Jx=0$ respectively require $a=0$ and $b=c=0$.
The two annihilators thus have orders $16$ and $8$. An
anti-isomorphism would interchange them, so $P$ is not isomorphic
to its opposite. The two generators used are $E_{22}+E_{13}$
and $E_{33}+E_{12}$. Their two products isolate the off-diagonal
matrix units.

\item \textbf{Recognition.} Among all $2^{15}$ menus on four points
the algorithm accepted exactly four. Independently, the only
possible ring has order two. All three partitions into pairs
must occur, and either of the two trivial partitions is optional.
The test also rejects Example~\ref{ex:separate} and a column
whose zero class is unchanged but whose other classes fail the
coset test.
\item \textbf{Actions.} For $p=2,3$ the program enumerates the
$12$ and $19$ unital subrings of $M_2(\F_p)$ and compares direct
cyclic images with the two thresholds at levels one and two.
As a check beyond fields it repeats the comparison on all $45$
unital subrings of $M_2(\Z/4\Z)$, testing length one by outer
products modulo four. Of these rings, $25$ are unique at level
one in fixed coordinates and all $45$ at level two.
\item \textbf{Block spaces.} For the $67$ and $212$ subspaces of
$M_2(\F_2)$ and $M_2(\F_3)$ respectively, the program
compares the joint images of the orthogonal spaces with the
low-rank criterion, giving $98\,866$ ordered comparisons over
the two levels. In Example~\ref{ex:small} over $\F_2$ with $m=3$,
the numbers of input tuples in $Y^s$ distinguishing the two
upper-block spaces are $0,0,168$ for $s=1,2,3$. The last count
is the number of ordered bases.
\item \textbf{Characteristic four.} In Example~\ref{ex:four} we
take $m=2,3$ and both choices of $\delta$. For each binary
tuple use its zero-one lift on the first summand and zero on the
second. Comparing actual operator outputs modulo four, the first
distinctions occur at levels two and three respectively, on the
$6$ and $168$ ordered bases.
\end{itemize}

\Needspace{23\baselineskip}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\begingroup
\small
\setlength{\bibsep}{5pt}

\endgroup
\end{document}